\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdfauthor={Jeongmu RYU},pdftitle={Derivative sums for a Ramanujan-type series and Sun's Conjecture 5.24}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\dd}{\mathop{}\!d}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\usepackage[hmargin=1.34in,vmargin=1.22in]{geometry}
\begin{document}

\title[Derivative sums and Sun's Conjecture 5.24]{Derivative sums for a Ramanujan-type series\\
and Sun's Conjecture 5.24}
\author{\NoCaseChange{Jeongmu RYU}}
\date{}

\begin{abstract}
We prove the five derivative identities in Conjecture 5.24 of
Zhi-Wei Sun. The identities and the complex expansion used to derive
them have been formalized in Lean 4.
The sum of the translates of the underlying gamma quotient has expansion
$12/\pi^2-6t^2+8\pi^2t^4-252\zeta(3)t^5+O(t^6)$.
A Wilf--Zeilberger pair relates this sum to the alternating series in
Sun's Conjecture 5.13. We evaluate a nonzero boundary term by the discrete Laplace method.
The remaining boundary terms contribute $84\zeta(3)$ to the fifth
Taylor coefficient. We also derive the required expansion of the alternating
series by evaluating a finite part with Legendre polynomials.
\end{abstract}

\maketitle

\section{Introduction}

In his list of conjectural series identities, Sun \cite{Sun} asks for
the sums of the first five derivatives of
\begin{equation}\label{eq:g}
 \begin{aligned}
 g(x)&=\frac{P(x)}{6x+1}B(x),\qquad P(x)=92x^3+54x^2+12x+1,\\
 B(x)&=\frac{\Gamma(2x+1)^8\Gamma(3x+1)}
 {256^x\Gamma(x+1)^{13}\Gamma(6x+1)},\qquad x>-\tfrac16 .
 \end{aligned}
\end{equation}
Here $g$ is the function $g_{24}$ of \cite[Conjecture 5.24]{Sun}.
The value of the undifferentiated series, $12/\pi^2$, was conjectured by Sun
and proved by Au \cite[Example VIII]{Au}, as noted in
\cite[Remark 5.24]{Sun}. Uzuno\u{g}lu
\cite[\S6.3 and Table~1]{Uz} outlined the evaluations of the first
two derivative sums and listed the next three as open.
We obtain all five by studying the translates of the series.

\begin{theorem}\label{thm:main}
The function $S(t)=\sum_{n=0}^{\infty}g(n+t)$ is holomorphic near $0$ and
\begin{equation}\label{eq:main}
 S(t)=\frac{12}{\pi^2}-6t^2+8\pi^2t^4-252\zeta(3)t^5+O(t^6).
\end{equation}
In particular, the sums in \cite[(5.37)--(5.38)]{Sun} converge absolutely
and satisfy
\begin{equation}\label{eq:sums}
 \left(\sum_{n=0}^{\infty}g^{(j)}(n)\right)_{j=1}^5
 =\bigl(0,-12,0,192\pi^2,-30240\zeta(3)\bigr).
\end{equation}
\end{theorem}

Write $h=1/2$ throughout. For integers $m\ge0$, write
$(a)_m=\prod_{j=0}^{m-1}(a+j)$, including $(a)_0=1$.
The duplication and recurrence formulas for the gamma function give
\begin{equation}\label{eq:ratio}
 \begin{aligned}
 B(x)&=\frac{4^x\Gamma(x+h)^8}
 {\pi^{7/2}\Gamma(x+1)^5\Gamma(3x+h)},\\
 r(x)&=\frac{B(x+1)}{B(x)}
      =\frac{4(x+h)^8}{(x+1)^5(3x+h)_3}.
 \end{aligned}
\end{equation}
On $|t|\le1/12$, each summand is holomorphic and
$r(n+t)\to4/27$ uniformly. The factor $P(n+t)/(6n+6t+1)$ is
$O((n+1)^2)$ there. Thus the series converges normally near the origin.
Cauchy's formula gives absolute convergence of the differentiated sums
at zero and justifies termwise differentiation.

Our comparison series is
\begin{equation}\label{eq:U}
 \begin{aligned}
 A(x)&=4^{-x}\left(\frac{\Gamma(x+h)}{\sqrt{\pi}\,\Gamma(1+x)}\right)^5,
 &p(x)&=20x^2+8x+1,\\
 U(t)&=\sum_{n\ge0}(-1)^n p(n+t)A(n+t),
 &C(x)&=\cos(\pi x)A(x).
 \end{aligned}
\end{equation}
Thus $e^{\pi i t}U(t)$ is the translated sum of Sun's $g_{13}$.
The series for $U$ is holomorphic near $0$ by the same argument,
with limiting absolute ratio $1/4$.

The central step of the proof is a transformation
\begin{equation}\label{eq:overview}
 S(t)=\frac6{\pi^2}+\frac34\cos(\pi t)U(t)+\mathcal E(t),
 \qquad \mathcal E(t)=84\zeta(3)t^5+O(t^6).
\end{equation}
Sections~\ref{sec:wz}--\ref{sec:correction} prove this transformation.
A factor of $t^4$ in the initial row of the Wilf--Zeilberger (WZ)
pair reduces the calculation of $\mathcal E$ to two elementary sums.
The far boundary requires an asymptotic evaluation.

The expansion of $U$ needed in \eqref{eq:overview} also follows from
Patel \cite[Theorem~3.3, (3.26)]{Patel} on multiplication by $e^{-\pi i t}$.
For completeness, Sections~\ref{sec:bilateral} and~\ref{sec:legendre}
give a derivation starting from a transformation of Guillera \cite{Guillera}.
The finite part in this calculation is equivalent to an identity of
Au \cite[Example XV]{Au}. We evaluate it using odd Legendre moments.

\section{A WZ pair for the translated sum}\label{sec:wz}

Take $0<t<1/12$ and $x=n+t$ with $n,k$ nonnegative integers. Set
\begin{equation}\label{eq:W}
 W(x,k)=\frac{(h-x)_{2k}}{(h+3x)_{2k}}
 \left(\frac{(x+h)_k(x-h)_k}{(h)_k(1+h)_k}\right)^2.
\end{equation}
For fixed $x$, the first ratio contributes a power $k^{-4x}$ at infinity and the
second factor contributes $k^{4x-4}$. Thus the decay of $W$ is
independent of the shift $x$. Define
\begin{equation}\label{eq:HD}
 \begin{aligned}
 H(x)&=\frac{2x^4(x-1)(2x+1)^2}{(2x-1)^4},\\
 L(x,k)&=(2x+1)(92x^3-6x^2-14x+3)\\
       &\qquad +4k(k+3x)(20x^2+8x-3),\\
 D(x,k)&=\frac{x(2x+1)^2(4k^2-1)^2L(x,k)}
 {16(x+1)(2x-1)^4(4k-2x-1)(4k+6x+1)} .
 \end{aligned}
\end{equation}
Following the WZ method~\cite{WZ}, we take
\begin{equation}\label{eq:FG}
 \begin{aligned}
 F(x,k)&=B(x)W(x,k)(2k+x)H(x),\\
 G(x,k)&=B(x)W(x,k)D(x,k).
 \end{aligned}
\end{equation}

The first component $F$ is a normalization of Au's $\operatorname{Seed7}$
\cite[\S3.3, item~(11)]{Au}. With $(-1)^z=e^{\pi iz}$, set
\[
 \widetilde F(x,k)=\operatorname{Seed7}(x+1,\tfrac32-x,x,x,k-\tfrac12).
\]
Dividing by the term at $k=0$ gives
$\widetilde F(x,k)/\widetilde F(x,0)=(2k+x)W(x,k)/x$.
At $k=0$, the recurrence, duplication and reflection formulas for the
gamma function give
\[
 \frac{\widetilde F(x,0)}{xB(x)H(x)}
 =4\pi e^{\pi i(2x+1)}
 \frac{\Gamma(x)\Gamma(1-x)}{\Gamma(x+h)\Gamma(h-x)}
 =4\pi e^{\pi i(2x+1)}\cot(\pi x).
\]
Thus $\widetilde F(x,k)/F(x,k)$ is independent of $k$, nonzero and
$1$-periodic in $x$ on the chosen lattice.

For a function of $x$ put $\Delta f(x)=f(x+1)-f(x)$.

\begin{lemma}\label{lem:pair}
The functions in \eqref{eq:FG} satisfy
\begin{equation}\label{eq:WZ}
 F(x+1,k)-F(x,k)=G(x,k+1)-G(x,k).
\end{equation}
With
\[
 M(x)=\frac{x^4(6x-1)(3/2-x)}{(2x-1)^4},
 \qquad N(x)=-\frac{2x^4}{(2x-1)^2},
\]
the two boundary values are
\begin{equation}\label{eq:bounds}
 \begin{aligned}
 G(x,0)&=\Delta(BM)(x)-\frac{g(x)}{48},\\
 \lim_{k\to\infty}G(x,k)&=\Delta(CN)(x)-\frac{C(x)p(x)}{64}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The two ratios of $W$ are
\begin{align*}
 u&=\frac{W(x,k+1)}{W(x,k)}
 =\frac{(2k+h-x)_2}{(2k+h+3x)_2}
 \left(\frac{(k+x+h)(k+x-h)}{(k+h)(k+1+h)}\right)^2,\\
 v&=\frac{W(x+1,k)}{W(x,k)}
 =\frac{-x-h}{2k-x-h}\frac{(3x+h)_3}{(2k+3x+h)_3}
 \left(\frac{(k+x+h)(k+x-h)}{(x+h)(x-h)}\right)^2.
\end{align*}
All denominators and $B(x)W(x,k)$ are nonzero on the chosen lattice.
After division by $B(x)W(x,k)$, \eqref{eq:WZ} becomes
\begin{equation}\label{eq:rational}
 r(x)v(2k+x+1)H(x+1)-(2k+x)H(x)=uD(x,k+1)-D(x,k).
\end{equation}
For an explicit polynomial check, put $b=4k-2x$, $c=4k+6x$ and
$Q=(4(k+x)^2-1)^2$. Multiplying the left side minus the right side by
\[
 \frac{16(x+1)(2x-1)^4(b-1)(c+1)(c+3)(c+5)}{x(2x+1)^2}
\]
gives the polynomial
\begin{align*}
 &-4(2x+1)(2x+3)^2(2x-1)^2(2k+x+1)Q\\
 &-32x^3(x^2-1)(2k+x)(b-1)(c+1)(c+3)(c+5)\\
 &-(b^2-1)Q L(x,k+1)+(c+3)(c+5)(4k^2-1)^2L(x,k),
\end{align*}
which vanishes on expanding \eqref{eq:HD}. To recover $D$ from the shifts,
use the ansatz $(4k^2-1)^2(a_0+a_1k+a_2k^2)/((b-1)(c+1))$.
Comparing coefficients of $k$ in \eqref{eq:rational} gives the three
functions $a_i(x)$ in \eqref{eq:HD}.

At $k=0$, the first formula in \eqref{eq:bounds} follows by substituting
$r$ and $M$ in
\[
 D(x,0)=r(x)M(x+1)-M(x)-\frac{P(x)}{48(6x+1)} .
\]
For the other endpoint, the gamma quotient asymptotic and the reflection
formula give
\begin{align*}
 \lim_{k\to\infty} k^4 B(x)W(x,k)
 &=B(x)2^{-4x}\frac{\Gamma(h+3x)}{\Gamma(h-x)}
 \left(\frac{\Gamma(h)\Gamma(1+h)}{\Gamma(x+h)\Gamma(x-h)}\right)^2\\
 &=\frac{(2x-1)^2}{16}C(x).
\end{align*}
Multiplication by $\lim_{k\to\infty}D(x,k)/k^4$ therefore gives
\[
 \lim_{k\to\infty}\frac{G(x,k)}{C(x)}
 =\frac{x(2x+1)^2(20x^2+8x-3)}{64(x+1)(2x-1)^2}.
\]
Using $C(x+1)/C(x)=-(x+h)^5/(4(x+1)^5)$, this is
$\Delta(CN)(x)/C(x)-p(x)/64$, as required.
\end{proof}

\section{The limiting row}\label{sec:row}

For fixed $x$ on our lattice, $F(x,k)=O_x((k+1)^{-3})$.
To sum \eqref{eq:WZ} in the $x$ direction we must also evaluate the
limit of the row sum
\[
 T(x)=\sum_{k\ge0}F(x,k).
\]
Although each fixed summand tends to zero as $x\to+\infty$,
the terms with $k$ near $(\sqrt3-1)x/2$ make a nonzero contribution.

\begin{lemma}\label{lem:row}
For real $x\to+\infty$ we have
\begin{equation}\label{eq:Tlimit}
 \lim_{x\to+\infty}T(x)=\frac{1}{8\pi^2}.
\end{equation}
\end{lemma}

\begin{proof}
For $x\ge2$ the product definition of $W$ gives
$(h-x)_{2k}=\Gamma(x+h)/\Gamma(x+h-2k)$, where the reciprocal gamma
function vanishes at every nonpositive integer. By \eqref{eq:ratio},
\begin{equation}\label{eq:Fgamma}
 \begin{aligned}
 K(x)&=\frac{4^xH(x)(x-h)^2}{4\pi^{3/2}}
       \left(\frac{\Gamma(x+h)}{\Gamma(x+1)}\right)^5,\\
 F(x,k)&=\frac{K(x)(x+2k)}{(x+k-h)^2(k+h)^2}
 \frac{\Gamma(x+k+h)^4}
 {\Gamma(k+h)^4\Gamma(x-2k+h)\Gamma(3x+2k+h)} .
 \end{aligned}
\end{equation}
In particular $K(x)\sim 4^xx^{5/2}/(8\pi^{3/2})$.

Put $a=k/x$. With $0\log 0=0$, the exponential rate is
\begin{align*}
 E(a)={}&\log4+4(1+a)\log(1+a)-4a\log a\\
        &-(1-2a)\log|1-2a|-(3+2a)\log(3+2a).
\end{align*}
Indeed, for $y\ge0$ the ratio $\Gamma(y+h)/(y/e)^y$ lies between
two positive constants, by continuity at $0$ and Stirling's formula
at infinity. If $2k>x$ we use
\[
 \frac{1}{\Gamma(x-2k+h)}
   =\frac{\cos(\pi x)}{\pi}\Gamma(2k-x+h).
\]
Applying these bounds to \eqref{eq:Fgamma} cancels the linear and
$x\log x$ terms of the exponent and yields, for an absolute $C_1$,
\begin{equation}\label{eq:global}
 |F(x,k)|\le
 \frac{C_1 x^{7/2}(1+2a)}{(x+k)^2(k+1)^2}e^{xE(a)}
 \le \frac{2C_1x^{3/2}}{(k+1)^2}e^{xE(a)}.
\end{equation}
This bound holds on both sides of $2k=x$ and at equality.

For $a>0$, $a\ne1/2$,
\[
 E'(a)=2\log\frac{|1-2a|(1+a)^2}{a^2(3+2a)}.
\]
The numerator of the ratio minus its denominator is $1-6a^2-4a^3$
for $a<1/2$ and $-1$ for $a>1/2$. Hence $E$ has a unique maximum at
$\alpha=(\sqrt3-1)/2$. Substitution of
$2\alpha(1+\alpha)=1$, $1-2\alpha=2\alpha^2$ and
$3+2\alpha=2(1+\alpha)^2$ gives
\[
 E(\alpha)=0,\qquad E''(\alpha)=-24 .
\]
By monotonicity, outside any fixed small neighborhood of $\alpha$
we have $E(a)\le-c$ for some $c>0$, even as $a\to\infty$.
By \eqref{eq:global} the sum of the absolute values there is
$O(x^{3/2}e^{-cx})$.

On a sufficiently small closed interval about $\alpha$ contained in
$(0,1/2)$, Stirling's formula in \eqref{eq:Fgamma} gives uniformly
\[
 F(x,k)=\frac{e^{xE(a)}}{\sqrt{x}}\,
 \frac{1+2a}{16\pi^{5/2}(1+a)^2a^2}
 \bigl(1+O(x^{-1})\bigr).
\]
For $y=(k-\alpha x)/\sqrt{x}$ in a bounded set we have
$xE(a)=-12y^2+O(|y|^3/\sqrt{x})$.
Throughout the interval, $xE(a)\le-c_1y^2$ for some $c_1>0$.
This Gaussian bound controls both tails of the Riemann sums uniformly
in the translation of the mesh $1/\sqrt{x}$. Their limit is
\[
 \frac{\sqrt3}{4\pi^{5/2}}\int_{\R}e^{-12y^2}\dd y
 =\frac{1}{8\pi^2}.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:reduce}
For $0<t<1/12$,
\begin{equation}\label{eq:reduction}
 \begin{aligned}
 S(t)&=\frac6{\pi^2}+\frac34\cos(\pi t)U(t)+\mathcal E(t),\\
 \mathcal E(t)&=48\bigl(C(t)N(t)-B(t)M(t)-T(t)\bigr).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
First sum \eqref{eq:WZ} in $k$ and use \eqref{eq:bounds}. This gives
\[
 \Delta T(x)=\Delta(CN-BM)(x)-\frac{C(x)p(x)}{64}+\frac{g(x)}{48}.
\]
Next sum over $x=t,t+1,\ldots,t+m-1$ and let $m\to\infty$.
Both $BM$ and $CN$ decay geometrically. Since
$\sum_{n\ge0}C(n+t)p(n+t)=\cos(\pi t)U(t)$, Lemma~\ref{lem:row}
gives \eqref{eq:reduction}. This order of summation requires no
interchange of two infinite sums.
\end{proof}

\section{The correction from the initial row}\label{sec:correction}

\begin{lemma}\label{lem:correction}
At the origin,
\[
 \mathcal E(t)=84\zeta(3)t^5+O(t^6).
\]
\end{lemma}

\begin{proof}
Write $T(t)=B(t)H(t)J(t)$, where
\[
 J(t)=\sum_{k\ge0}(2k+t)W(t,k).
\]
The gamma quotient asymptotic in \eqref{eq:W} gives
$W(t,k)=O((k+1)^{-4})$ uniformly in a complex neighborhood of $0$.
Consequently $J$ is holomorphic there. Since $H(t)=O(t^4)$ we need
only $J(0)$ and $J'(0)$.

Put $w_k=W(0,k)=(4k^2-1)^{-2}$ and
$\ell_k=\partial_t W(0,k)/w_k$. We have
\begin{align*}
 2kw_k&=\tfrac14\bigl((2k-1)^{-2}-(2k+1)^{-2}\bigr),\\
 \ell_{k+1}-\ell_k
 &=-\frac8{4k+1}-\frac8{4k+3}+\frac4{2k+1}+\frac4{2k-1},
\end{align*}
where the second equality follows by logarithmic differentiation of $u$
in Lemma~\ref{lem:pair}. The first gives $J(0)=1/4$.
Since $\ell_0=0$ and $\ell_k=O(\log(k+2))$, summation by parts gives
\[
 J'(0)=\sum_{k\ge0}\left(w_k+
       \frac{\ell_{k+1}-\ell_k}{4(2k+1)^2}\right).
\]
Setting $m=2k+1$, we can write the summand as
\[
 \frac14\left(\frac1{(m-2)^2}-\frac1{m^2}\right)
 +\frac1{m^3}
 +8\left(\frac1m-\frac1{2m-1}-\frac1{2m+1}\right).
\]
The first term sums to $1/4$ by telescoping. The last parenthesis summed over
$k=0,\ldots,q-1$ is $-\sum_{j=q}^{2q-1}(2j+1)^{-1}$, which tends to
$-\tfrac12\log 2$. It follows that
\begin{equation}\label{eq:Jprime}
 J'(0)=\tfrac14-4\log 2+\tfrac78\zeta(3).
\end{equation}

Let $\lambda=\log 2$. From \eqref{eq:g}, \eqref{eq:U} and \eqref{eq:HD}
we have $B'(0)=-8\lambda$, $C'(0)=A'(0)=-12\lambda$ and
$H(t)=-2t^4(1+11t+O(t^2))$. Hence
\begin{align*}
 C(t)N(t)&=-2t^4+(-8+24\lambda)t^5+O(t^6),\\
 B(t)M(t)&=-\tfrac32t^4+(-2+12\lambda)t^5+O(t^6),\\
 T(t)&=-\tfrac12t^4+
 \left(-6+12\lambda-\tfrac74\zeta(3)\right)t^5+O(t^6).
\end{align*}
The fourth powers and the logarithmic terms cancel in
\eqref{eq:reduction}, leaving $48\cdot\tfrac74\zeta(3)t^5+O(t^6)$.
\end{proof}

\section{Bilateral completion of the alternating series}\label{sec:bilateral}

We now derive the expansion
\begin{equation}\label{eq:Uexp}
 U(t)=\frac8{\pi^2}\cos(\pi t)+8\pi^2t^4-448\zeta(3)t^5+O(t^6).
\end{equation}
We use Guillera's transformation \cite[\S3.1, (13)]{Guillera}
and the bilateral completion used in \cite[(3.9)--(3.11)]{Patel}.
We include proofs of both steps.

\begin{lemma}\label{lem:bilateral}
For real $t>0$,
\begin{equation}\label{eq:tail}
 \begin{aligned}
 U(t)&=\frac8{\pi^2}\cos(\pi t)+16t^5A(t)\mathcal M(t),\\
 \mathcal M(t)&=\sum_{m=1}^{\infty}(2m-t-h)
 \left(\frac{(1-t)_{m-1}}{(h)_m}\right)^4 .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For $\sigma=\Re t>0$ and $k\in\Z$ put
\[
 b(t,k)=
 \begin{cases}
 ((h)_k/(1+t)_k)^4,&k\ge0,\\
 ((-t)_m/(h)_m)^4,& k=-m<0.
 \end{cases}
\]
Define
\begin{align*}
 q(t)&=\frac{A(t+1)}{A(t)}=\frac{(t+h)^5}{4(1+t)^5},\\
 V(t,k)&=8t(4k+2t+1)b(t,k),\\
 Z(t,k)&=\bigl(8k^2+(24t+4)k+p(t)\bigr)b(t,k).
\end{align*}
We have a second difference identity
\begin{equation}\label{eq:wz2}
 V(t,k)+q(t)V(t+1,k)=Z(t,k)-Z(t,k+1).
\end{equation}
Indeed the ratios $b(t,k+1)/b(t,k)$ and $b(t+1,k)/b(t,k)$ are
$((k+h)/(k+1+t))^4$ and $((1+t)/(k+1+t))^4$, respectively.
With $u=k+h$, $v=t+h$, the resulting polynomial identity is
\[
 (2u^2-2uv+v^2)(u+v)^4
 =(2u^2+6uv+5v^2)u^4+(2u+v)v^5 .
\]
Continuity gives \eqref{eq:wz2} at all exceptional values of the ratios.

As $k\to\pm\infty$ we have $b(t,k)=O(|k|^{-2-4\sigma})$
locally uniformly in the right half-plane, by the gamma quotient
asymptotic. In particular $Z(t,k)\to0$ at each end and both tails
of the series of $V$ converge normally. Let $Y(t)=\sum_{k\ge0}V(t,k)$.
Summation of \eqref{eq:wz2} for $k\ge0$ gives
\[
 Y(t)+q(t)Y(t+1)=p(t).
\]
For real $t>0$, $b(t+n,k)\le b(t,k)$ when $n,k\ge0$,
so $Y(t+n)=O_t((n+1)^2)$. As $0<q(t+n)<1/4$,
iteration of the recurrence gives
\begin{equation}\label{eq:Guillera}
 A(t)Y(t)=\sum_{n\ge0}(-1)^n A(t+n)p(t+n)=U(t).
\end{equation}

Consider now the bilateral sum
\[
 D_*(t)=A(t)\sum_{k\in\Z}V(t,k).
\]
Its evaluation is a special case of Dougall's bilateral
\( {}_5H_5 \) summation (see \cite[p.~1618]{Chu}, with $a=t+h$ and
$b=c=d=e=h$). We give a short argument from \eqref{eq:wz2}.
Summing over all $k$ yields $D_*(t+1)=-D_*(t)$, which extends
$D_*$ holomorphically to the whole plane.

To bound $D_*$, take $1\le\sigma\le2$ and put $s=\Im t$. For $k\ge0$,
$|b(t,k)|\le ((h)_k/(2)_k)^4$. For $m\ge3$ the gamma integral gives
\[
 |b(t,-m)|\le
 \left(\frac{\Gamma(h)\Gamma(m-\sigma)}{\Gamma(m+h)}
 \left|\frac{1}{\Gamma(-t)}\right|\right)^4.
\]
The reciprocal gamma function is entire. At $t=1,2$, both
$1/\Gamma(-t)$ and $(-t)_m$ vanish for $m\ge3$.
The quotient $\Gamma(m-\sigma)/\Gamma(m+h)$ is $O(m^{-3/2})$
uniformly. Stirling's formula gives
$|1/\Gamma(-t)|^4=O((1+|s|)^{10}e^{2\pi|s|})$.
Since $V(t,-1)$ and $V(t,-2)$ are polynomials in $t$ and $A(t)$ is
bounded on the strip, we obtain
\[
 |D_*(t)|\le C_2(1+|s|)^{12}e^{2\pi|s|}.
\]
Antiperiodicity extends this estimate to any strip of width two.
In the Fourier coefficient integral for frequency $j$ of the
$2$-periodic function $D_*$, shift the path by
$-i\operatorname{sgn}(j)Y$ and let $Y\to+\infty$.
The two vertical sides cancel. For $|j|>2$ the shifted integral is
$O((1+Y)^{12}e^{-\pi(|j|-2)Y})$, so the coefficient vanishes. Even frequencies vanish by antiperiodicity.
At $t=h$ we have $V(h,k)=8/(2k+1)^3$, so pairing $k$ with $-1-k$
gives $D_*(h)=0$. Thus $D_*$ is a constant multiple of $\cos(\pi t)$.

To find the constant, let $t\downarrow0$. Uniformly for $k\ge1$,
\[
 V(t,k)=\frac{32t\Gamma(1+t)^4}{\pi^2}k^{-1-4t}
         +O(tk^{-2-4t}).
\]
The $k=0$ term is $O(t)$, and $(-t)_m=-t(1-t)_{m-1}$ gives
$V(t,-m)=O(t^5m^{-1-4t})$. Since $\zeta(1+4t)\sim1/(4t)$
and $A(0)=1$, we conclude that $D_*(0)=8/\pi^2$.
Finally $A(t)\sum_{m\ge1}V(t,-m)=-16t^5 A(t)\mathcal M(t)$.
Subtracting this negative-index part from $D_*(t)$ and applying
\eqref{eq:Guillera} proves \eqref{eq:tail}.
\end{proof}

\section{A finite part from odd Legendre moments}\label{sec:legendre}

The pole of $\mathcal M$ supplies the fourth-order term of $U$.
To obtain the fifth-order term we need the constant left after subtracting
that pole. For $|t|\le1/8$, Stirling's formula gives
\[
 (2m-t-h)\left(\frac{(1-t)_{m-1}}{(h)_m}\right)^4
 -\frac{2\pi^2 m^{-1-4t}}{\Gamma(1-t)^4}
 =O(m^{-2-4\Re t})=O(m^{-3/2})
\]
uniformly. Let $R(t)$ be the sum of these differences. It is holomorphic
near $0$, and for $t\downarrow0$,
\begin{equation}\label{eq:finite}
 \mathcal M(t)=\frac{2\pi^2}{\Gamma(1-t)^4}\zeta(1+4t)+R(t)
 =\frac{\pi^2}{2t}+R(0)+O(t).
\end{equation}
Indeed, the constant terms involving Euler's constant cancel since
$\zeta(1+4t)=1/(4t)+\gamma+O(t)$ and
$\Gamma(1-t)^{-4}=1-4\gamma t+O(t^2)$.

\begin{lemma}\label{lem:finite}
We have
\begin{equation}\label{eq:constant}
 \frac{R(0)}{\pi^2}=\sum_{m\ge1}
 \left[\left(2m-\tfrac12\right)\frac{\Gamma(m)^4}{\Gamma(m+h)^4}
 -\frac2m\right]
 =6\log 2-\frac{28}{\pi^2}\zeta(3).
\end{equation}
\end{lemma}

\begin{proof}
The first equality follows from the definition of $R$.
For the second, let $P_j$ be the Legendre polynomial normalized by
$P_j(1)=1$ and set
\[
 I_j=\int_0^\pi \theta P_j(\cos\theta)\dd\theta .
\]
We have $I_0=\pi^2/2$ and $I_1=-2$. For $j\ge1$, with all
polynomials evaluated at $\cos\theta$, we use
\begin{align*}
 (2j+1)\sin\theta\,\frac{\dd}{\dd\theta}P_j(\cos\theta)
   &=j(j+1)(P_{j+1}-P_{j-1}),\\
 (2j+1)\cos\theta\,P_j&=(j+1)P_{j+1}+jP_{j-1}.
\end{align*}
Multiply the first equation by $\theta$ and integrate by parts.
The integral of $\sin\theta\,P_j(\cos\theta)$ vanishes by orthogonality.
The second equation then gives $(j+1)^2I_{j+1}=j^2I_{j-1}$, whence
\begin{equation}\label{eq:moments}
 I_j=(-1)^j\frac{\pi}{2}
 \frac{\Gamma((j+1)/2)^2}{\Gamma((j+2)/2)^2}.
\end{equation}
In particular $I_{2m-1}^2$ contains exactly the quotient in
\eqref{eq:constant}.

The squares of these moments require a subtraction at the endpoints.
For $y=\cos\theta$ with $0<\theta<\pi$, put
\[
 X(y)=\frac{\theta-\pi/2}{\sin\theta},\qquad
 Y_0(y)=\frac\pi2\bigl(w(y)-w(-y)\bigr),\qquad
 w(y)=\frac1{\sqrt{2(1+y)}} .
\]
Both $X$ and $Y_0$ are odd. The difference $X-Y_0$ extends continuously
to $[-1,1]$, with limit $1-\pi/4$ at $1$, while $X+Y_0$ is integrable.
For odd $j$ we have
\[
 \int_{-1}^1 X(y)P_j(y)\dd y=I_j,\qquad
 \int_{-1}^1 Y_0(y)P_j(y)\dd y=\frac{\pi(-1)^j}{j+h}.
\]
For the second identity apply orthogonality to the generating function
$(1+2ry+r^2)^{-1/2}=\sum_{j\ge0}(-r)^jP_j(y)$ and let $r\uparrow1$.
For $1/2\le r<1$ its left side is bounded by $\sqrt2\,w(y)$.

Put $z=(j+1)/2$. Stirling's formula gives
\[
 \left(\frac{\Gamma(z)}{\Gamma(z+1/2)}\right)^2
 =\frac1z\left(1+\frac{1}{4z}+O(z^{-2})\right).
\]
Substituting in \eqref{eq:moments}, we obtain
\[
 \frac{(-1)^j I_j}{\pi}
 =\frac{1}{j+1}+\frac{1}{2(j+1)^2}+O(j^{-3})
 =\frac{1}{j+h}+O(j^{-3}).
\]
Thus the Legendre coefficients of $X-Y_0$, including the factor $j+h$,
are $O(j^{-2})$. Since $|P_j(y)|\le1$ on $[-1,1]$, the series converges
absolutely and uniformly. Orthogonality and the density of polynomials
identify its sum with $X-Y_0$. We may therefore multiply by $X+Y_0$
and integrate term by term, without separating the two divergent
square integrals. Using $j=2m-1$ gives
\begin{equation}\label{eq:reg}
 \frac{\pi^2}{4}\sum_{m\ge1}\left[
 (2m-h)\frac{\Gamma(m)^4}{\Gamma(m+h)^4}-\frac2{m-1/4}\right]
 =\int_{-1}^{1}(X^2-Y_0^2)\dd y .
\end{equation}

Since $Y_0(\cos\theta)^2=(\pi^2/4)(\csc^2\theta-\csc\theta)$,
the right side of \eqref{eq:reg} equals
\[
 \frac{\pi^3}{4}-\int_0^\pi\frac{\theta(\pi-\theta)}{\sin\theta}\dd\theta .
\]
The last integral is $7\zeta(3)$. To see this, integrate by parts with
the primitive $\log\tan(\theta/2)$ of $\csc\theta$. The boundary terms
vanish. For $0<r<1$ use
\[
 \log\left|\frac{1-re^{i\theta}}{1+re^{i\theta}}\right|
 =-2\sum_{\substack{j\ge1\\j\ {\rm odd}}}
 \frac{r^j\cos(j\theta)}{j}.
\]
The left side tends to $\log\tan(\theta/2)$ as $r\uparrow1$ and is bounded in absolute value by
$C_3+|\log\theta|+|\log(\pi-\theta)|$. For odd $j$,
$\int_0^\pi(\pi-2\theta)\cos(j\theta)\dd\theta=4/j^2$.
Dominated convergence thus gives $8\sum_{j\ge1,\ j\ {\rm odd}}j^{-3}
=7\zeta(3)$.

Finally, with $\psi=\Gamma'/\Gamma$, the reflection and duplication
formulas give
\[
 2\sum_{m\ge1}\left(\frac1{m-1/4}-\frac1m\right)
 =2\bigl(\psi(1)-\psi(3/4)\bigr)=6\log 2-\pi .
\]
Adding this to \eqref{eq:reg} after multiplication by $4/\pi^2$
proves \eqref{eq:constant}.
\end{proof}

\newpage
\section{Proof of the theorem}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $A(t)=1-12(\log 2)t+O(t^2)$, Lemma~\ref{lem:finite} and
\eqref{eq:finite} give
\[
 A(t)\mathcal M(t)=\frac{\pi^2}{2t}-28\zeta(3)+O(t).
\]
Substitution into \eqref{eq:tail} proves \eqref{eq:Uexp}. In particular,
\begin{align*}
 \frac34\cos(\pi t)U(t)
 &=\frac6{\pi^2}\cos^2(\pi t)+6\pi^2t^4-336\zeta(3)t^5+O(t^6)\\
 &=\frac6{\pi^2}-6t^2+8\pi^2t^4-336\zeta(3)t^5+O(t^6).
\end{align*}
By Proposition~\ref{prop:reduce} and Lemma~\ref{lem:correction} we add
$6/\pi^2$ and $84\zeta(3)t^5+O(t^6)$ to this expression. This proves
\eqref{eq:main} for real $t\downarrow0$. Holomorphy at $0$ implies
that the coefficients just computed are the Taylor coefficients of $S$.
Multiplying them by $j!$ gives \eqref{eq:sums}. In particular,
\[
 \sum_{n=0}^{\infty}g^{(5)}(n)
 =5!(-336+84)\zeta(3)=-30240\zeta(3).\qedhere
\]
\end{proof}

\section*{Formal verification and authorship}
In Lean~4.24.0 with Mathlib~v4.24.0,
\href{https://github.com/nogongpal-pixel/Sun-Conjecture-5.24-5.18-paper/blob/d42dc1ea6b5d9671b4e6a9bbd7ef068deec97e08/lean/Sun524.lean}{\texttt{Sun524.sun\_conjecture\_5\_24}}
proves the five identities in \eqref{eq:sums}.
The \href{https://github.com/nogongpal-pixel/Sun-Conjecture-5.24-5.18-paper/blob/d42dc1ea6b5d9671b4e6a9bbd7ef068deec97e08/lean/Audit.lean}{statement audit} spells out the gamma
quotient and uses Mathlib's Riemann zeta function. In the same namespace,
\texttt{absolute\_convergence} covers every derivative order and
\texttt{main\_expansion} gives \eqref{eq:main} for complex shifts.
The \href{https://github.com/nogongpal-pixel/Sun-Conjecture-5.24-5.18-paper/blob/d42dc1ea6b5d9671b4e6a9bbd7ef068deec97e08/lean/Replay.lean}{kernel replay} checks the local declarations
with the external libraries preloaded. The
\href{https://github.com/nogongpal-pixel/Sun-Conjecture-5.24-5.18-paper/blob/d42dc1ea6b5d9671b4e6a9bbd7ef068deec97e08/lean/README.md}{proof guide} describes the treatment of the
limiting row and the Legendre moments.

The author requested this investigation. OpenAI Codex developed the
argument, including the WZ pair in Section~\ref{sec:wz}, wrote the
manuscript and Lean proofs, and ran symbolic and numerical checks
with SymPy, mpmath and Arb. Independent human review is pending.


\begin{thebibliography}{9}

\bibitem{Au}
K.~C. Au,
\emph{Wilf-Zeilberger seeds and non-trivial hypergeometric identities},
J. Symbolic Comput. \textbf{130} (2025), article 102421.
\href{https://arxiv.org/abs/2312.14051v4}{arXiv:2312.14051v4}.

\bibitem{Chu}
W.~Chu,
\emph{Nonterminating well-poised hypergeometric series},
Hacet. J. Math. Stat. \textbf{49} (2020), no.~5, 1611--1624.
\href{https://doi.org/10.15672/hujms.548103}{doi:10.15672/hujms.548103}.

\bibitem{Guillera}
J.~Guillera,
\emph{Hypergeometric identities for 10 extended Ramanujan-type series},
Ramanujan J. \textbf{15} (2008), no.~2, 219--234.
\href{https://arxiv.org/abs/1104.0396v1}{arXiv:1104.0396v1}.

\bibitem{Patel}
S.~N. Patel,
\emph{Fifth-order derivative-sum identities for two balanced gamma quotients:
bilateral summation and level-2 WZ reduction},
Zenodo preprint (2026).
\href{https://doi.org/10.5281/zenodo.21460870}{doi:10.5281/zenodo.21460870}.

\bibitem{Sun}
Z.-W. Sun,
\emph{Various conjectural series identities},
preprint (2026).
\href{https://arxiv.org/abs/2603.29973v3}{arXiv:2603.29973v3}.

\bibitem{Uz}
\c{C}.~Uzuno\u{g}lu,
\emph{Shifted sums and some conjectural series of Z.-W. Sun:
three proofs and several partial evaluations},
\href{https://hexagonmath.org/pdf/2612.00076v1}{Hexagon preprint 2612.00076v1}
(2026).

\bibitem{WZ}
H.~S. Wilf and D.~Zeilberger,
\emph{Rational functions certify combinatorial identities},
J. Amer. Math. Soc. \textbf{3} (1990), 147--158.
\href{https://doi.org/10.1090/S0894-0347-1990-1007910-7}{doi:10.1090/S0894-0347-1990-1007910-7}.

\end{thebibliography}
\end{document}